\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={A bound for the first nonpositive coefficient in Hall's problem},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\title{A bound for the first nonpositive coefficient in Hall's problem}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a product of positive real powers of complex linear factors with real Taylor coefficients, we give an explicit bound, independent of the locations of the factors, for the first nonpositive coefficient after the constant term. The bound is linear in the total exponent and number of factors when every nonreal parameter lies in the closed left half-plane. The general bound involves a product over conjugate pairs in the open right half-plane.
\end{abstract}

\section{Hall's question}
For $n\ge1$ consider the germ
\[
 f(z)=\prod_{j=1}^n (1-\zeta_j z)^{\beta_j}
      =1+\sum_{k\ge1} a_kz^k,\qquad
 \zeta_j\in\C,\quad \beta_j>0,\quad a_k\in\mathbb R.
\]
Take powers with value one at zero. Put $B=\sum_j\beta_j$ and $N(f)=\min\{k\ge1:a_k\le0\}$, with value infinity for the empty set. R.~Hall asks for a sharp or good uniform upper bound in terms of the exponents \cite[Problem 7.34]{HL}. The problem records finiteness and the sharp integer case. We give an explicit estimate. Its dependence on the number of pairs can be exponential, and the question of sharp growth remains.

Discard zero parameters and merge equal parameters by adding their exponents. Nonreal parameters then occur in conjugate pairs with equal exponents, since the rational function $f'/f$ is real on a real interval and its residues at $1/\zeta_j$ are the merged exponents. List the pairs with positive real part as $\rho_j e^{\pm\mathrm{i}\theta_j}$ with
$\pi/2>\theta_1\ge\cdots\ge\theta_t>0$. Write $b_j$ for the exponent of \emph{each} member of pair $j$.

\begin{theorem}\label{main}
Put $C(M)=1+\cot(\pi/(4M))$,
$M_0=\lceil B+n\rceil$ and
$M_j=5M_{j-1}+\lceil b_j C(M_{j-1})\rceil$. Then
\[
 N(f)\le M_t < (M_0+1)\prod_{j=1}^t(5+\gamma b_j),\qquad \gamma=4/\pi+1/M_0.
\]
In particular, for $m=\lfloor n/2\rfloor\ge1$ the location-independent bound
\[
 N(f)<(\lceil B+n\rceil+1)(5+\gamma B/(2m))^m
\]
holds. Here $\gamma<2$ since $M_0\ge2$. If $t=0$, or if $n\le2$, then $N(f)\le\lceil B+n\rceil$.
\end{theorem}

For $n=1$ the last bound is sharp by the binomial expansion of $(1+z)^B$. For positive integral exponents the sharper $B+1$ follows from degree and is attained when all $\zeta_j=-1$.

\section{A coefficientwise bound for a logarithmic derivative}
For real polynomials write $A\preceq B'$ if $B'-A$ has nonnegative coefficients. Suppose a real germ $g=\sum c_k z^k$, $c_0=1$, satisfies
\[
 Qzg'=Pg,\qquad Q(0)=1,\quad P(0)=0,\quad
 0\preceq Q,\quad P\preceq LQ,\quad \deg P,\deg Q\le D
\]
with $L>0$. At $k=\lceil D+L\rceil$ coefficient comparison gives
\[
 k c_k=\sum_{l=1}^D \big(P_l-(k-l)Q_l\big)c_{k-l}
\]
with every parenthesis nonpositive. Thus $N(g)\le k$. When multiplying germs, the degree bounds and the constants $L$ add. Indeed the new polynomials are $Q_1Q_2$ and $P_1Q_2+P_2Q_1$.

For $(q(z))^b$ with $q(0)=1$ and $0\preceq q$, use $Q=q$, $P=bzq'$ and $L=b\deg q$. The remaining factor has $q=1-2x\cos\theta+x^2$ with $\theta$ acute. Classical positive multiplier theory gives angle-dependent bounds for making coefficients nonnegative \cite{C,HR}. Here we also need to dominate the numerator after applying the same multiplier.

\begin{lemma}\label{sin}
Let $M\ge1$ be an integer, $\pi/(2M)\le\theta\le\pi/2$, and $q=1-2x\cos\theta+x^2$. There is a polynomial $S$ with $S(0)=1$ such that
\[
 0\preceq qS,\qquad xq'S\preceq C(M) qS,\qquad \deg(qS)=4M.
\]
\end{lemma}
\begin{proof}
Set $D=4M$, $\delta=\pi/D$, $s_l=\sin^2((l+1)\delta)$ for $0\le l\le D-2$, and zero outside this range. Use $S=\sum_l s_l x^l/s_0$. For $1\le l\le D-1$ the coefficient of $x^l$ in $s_0 qS$ equals
\[
 A_l=2\sin^2\delta+
 (2(1-\cos\theta)-4\sin^2\delta)\sin^2(l\delta)\ge2\sin^2\delta,
\]
since $\theta\ge2\delta$. This includes the endpoints of the range by $\sin 0=\sin(D\delta)=0$. The coefficient in $s_0 xq'S$ differs from $A_l$ by $s_{l-2}-s_l$, at most $\sin(2\delta)$. The ratio is therefore at most $1+\cot\delta=C(M)$. At degrees $0$ and $D$ the denominator coefficients are positive and the ratios are $0$ and $2$.
\end{proof}

\section{Removing a group of small angles}
\begin{proof}[Proof of Theorem~\ref{main}]
If $h(0)=1$ and $h$ has nonnegative coefficients through degree $K$, positivity of the coefficients of $f$ through $K$ implies the same for $hf$. We may thus remove all positive real parameters by multiplying by the inverse of their factors. The remaining real parameters and nonreal pairs with nonpositive real part give a product $g_0$ of powers of polynomials with nonnegative coefficients. Their combined degree bound is at most $n$ and their combined numerator bound is at most $B$. This gives $N(g_0)\le M_0$, also for the empty product.

Let $g_i$ include additionally the first $i$ acute pairs. We show inductively that $N(g_i)\le M_i$. If some $j\le i$ satisfies $\theta_j\le\pi/(2M_{j-1})$, remove all pairs numbered $j$ through $i$. Indeed for each such pair with parameters $\rho e^{\pm\mathrm{i}\theta}$ and exponent $b$ the inverse factor is
\[
 \exp\left(2b\sum_{l\ge1}\frac{\rho^l\cos(l\theta)}{l}z^l\right).
\]
Its coefficients through $M_{j-1}$ are nonnegative by the ordering of angles. If $g_i$ were positive in all these degrees, so would be $g_{j-1}$, a contradiction.

Otherwise apply Lemma~\ref{sin} to every pair $j\le i$ with $M=M_{j-1}$ and $x=\rho_j z$. The factor $q(x)^{b_j}$ admits the denominator $qS$ and numerator $b_j xq'S$. Section 2 gives
\[
 N(g_i)\le\left\lceil n+B+\sum_{j=1}^i \big(4M_{j-1}+b_j C(M_{j-1})\big)\right\rceil\le M_i.
\]
This proves the first inequality. Since $C(M)\le1+4M/\pi\le\gamma M$ for $M\ge M_0$, we have $M_j+1\le (5+\gamma b_j)(M_{j-1}+1)$, so the product estimate follows. Pad the $b_j$ by zeros to length $m$ and apply arithmetic-geometric mean using $2\sum b_j\le B$. Finally if $n\le2$ and $t>0$, the sole pair gives $a_1=-2b_1\rho_1\cos\theta_1<0$.
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI ChatGPT was used to develop the argument, draft and revise the text, check the proof and search the literature.


\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\bibitem{C} D.~R. Curtiss, Recent extensions of Descartes' rule of signs, \emph{Ann. of Math.} (2) \textbf{19} (1918), no.~4, 251--278.
\bibitem{HL} W.~K. Hayman and E.~F. Lingham,
\emph{Research Problems in Function Theory}, Fiftieth Anniversary Edition,
Problem Books in Mathematics, Springer, Cham, 2019.
\href{https://doi.org/10.1007/978-3-030-25165-9}{doi:10.1007/978-3-030-25165-9}.
See also \href{https://arxiv.org/abs/1809.07200}{arXiv:1809.07200}.
\bibitem{HR} H. Hong and B. Riggs, Optimality of Curtiss bound on Poincar\'e multiplier for positive univariate polynomials, preprint, 2023. \href{https://arxiv.org/abs/2301.00331v4}{arXiv:2301.00331v4}.
\end{thebibliography}
\end{document}